\documentclass[11pt,a4paper]{article}
\newcommand{\shorttitle}{Parallel NP computations in one R\'enyi entropy profile}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx,array}
\usepackage[left=25mm,right=25mm,top=26mm,bottom=25mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{xcolor,titlesec,fancyhdr,enumitem}
\definecolor{ink}{HTML}{183039}
\definecolor{accent}{HTML}{226B65}
\definecolor{grey}{HTML}{677577}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.6em}{}
\titlespacing*{\section}{0pt}{1.1em plus .25em minus .1em}{.35em}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.5em}{}
\titlespacing*{\subsection}{0pt}{.8em}{.3em}
\fancypagestyle{firstpage}{\fancyhead{}}

\setlist[enumerate]{leftmargin=1.7em,nosep,topsep=.3em}
\setlist[itemize]{leftmargin=1.5em,nosep,topsep=.3em}

\newenvironment{summarytext}{\begin{list}{}{\setlength{\leftmargin}{.8em}\setlength{\rightmargin}{.8em}}\item\relax\small\textbf{Abstract.}\ }{\end{list}\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\class}[1]{\mathsf{#1}}
\newcommand{\NISZK}{\class{NISZK}}
\newcommand{\prAM}{\class{prAM}}
\newcommand{\prcoAM}{\class{prcoAM}}
\newcommand{\prSBP}{\class{prSBP}}
\newcommand{\prcoSBP}{\class{prcoSBP}}

\newcommand{\EA}{\mathrm{EA}}
\newcommand{\TV}{\Delta}
\newcommand{\ThetaP}{\Theta_2^{\mathrm P}}
\newcommand{\BPTheta}{\mathrm{BP}\mathbin{\cdot}\ThetaP}
\newcommand{\GC}{\mathrm{GapCount}}

\hypersetup{pdftitle={Encoding Parallel NP Computations in One Rényi Entropy Profile},
  pdfauthor={Saman Farhat},
  pdfsubject={Computational complexity of entropy comparisons for classical circuit samplers},
  pdfkeywords={Rényi entropy, circuit samplers, nonadaptive NP queries, approximate counting, statistical zero knowledge}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Parallel NP computations in a Rényi entropy profile}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Encoding Parallel NP Computations in One Rényi Entropy Profile},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Encoding Parallel NP Computations in One Rényi Entropy Profile}{Saman Farhat}

\begin{summarytext}
For a circuit with \(n\) output bits, consider the first \(\lfloor\sqrt n\rfloor\) R\'enyi entropies, starting with Shannon entropy. Each entropy is promised to be high or low relative to two thresholds at least \(n^{-3}\) bits apart. The thresholds ensure that the high orders form a prefix. Deciding whether the prefix has odd length is complete for randomized polynomial time with one parallel batch of satisfiability (SAT) queries under bounded-error randomized many-one reductions. We give a deterministic reduction from polynomial-time computations with parallel SAT queries. The resulting circuit replaces a uniform word by zero on a rare independent event. Its threshold pairs depend only on \(n\) and have width half a bit. At the square output lengths of the construction, a rule given only these thresholds and independent samples needs at least \(2^{n/4}/3\) samples to succeed with probability \(2/3\) on every instance. If every upper threshold \(b_j\) for \(j\ge2\) corresponds to a collision probability \(2^{-(j-1)b_j}\ge n^{-c}\) for fixed \(c>0\), polynomially many samples suffice for all higher orders. The full problem with this restriction is complete for non-interactive statistical zero knowledge under deterministic many-one reductions.
\end{summarytext}

\section{One sampler, several entropy tests}\label{sec:family}

Suppose a circuit writes a uniform \(n\)-bit archive. Independently of its contents, the circuit occasionally erases the archive and reports the all-zero word. How much does this change the chance that two independently generated archives agree? What if we compare three?

Take \(n\) divisible by five and let the erasure probability be \(w=2^{-3n/5}\). Fix the two erasure decisions. Unless both archives are erased, one word is uniform and independent of the other, so the chance of agreement is \(2^{-n}\). Thus two archives agree with probability
\[
 (1-w^2)2^{-n}+w^2=2^{-n}+(1-2^{-n})2^{-6n/5}.
\]
The relative increase is less than \(2^{-n/5}\). Three uniform archives would agree with probability \(2^{-2n}\). Erasing all three already has probability \(w^3=2^{-9n/5}\), a factor \(2^{n/5}\) larger. The erasures barely affect agreement in pairs and dominate agreement in triples.

Agreement of \(j\) independent outputs is called a \(j\)-way collision. For \(j\ge2\) the R\'enyi entropy of order \(j\) expresses the probability of this collision on a logarithmic scale, with higher entropy corresponding to fewer collisions. We use a sequence of such comparisons on one distribution, beginning at order one with Shannon entropy. Each order has its own thresholds for high and low entropy. We require the high orders to form an initial segment and ask whether its length is odd. Parity gives a single bit, yet moving the endpoint by just one order always changes that bit.

How much can the circuit encode in the location of this endpoint? We show that its parity can give the result of any polynomial-time decision based on a parallel batch of satisfiability queries. Each query asks whether some assignment makes a given Boolean circuit output one. All the questions are chosen before any answer is known. At a given output length we can fix all the entropy thresholds before we know any of the questions (Theorem~\ref{thm:public-erasure}).

To see the difficulty, suppose several queries have yes answers. Satisfying assignments certify a subset of them. How can we tell whether the subset omits another yes answer? We assign a score to each certified subset so that the complete set of yes answers has the largest score and the last bit of that score is the decision. The erasure circuit chooses a score threshold and tests a random certificate. We weight larger score thresholds so that one successful certificate there outweighs all contributions from smaller thresholds combined. As in the example, the number of archives compared determines when the extra mass at zero matters.

\subsection{The profile promise}
All logarithms are to base two unless written \(\ln\). For an integer \(t\ge0\), let \(U_t\) be uniform on \(\{0,1\}^t\). A \emph{sampler} is a circuit \(C\) with \(q\ge0\) random input bits and \(n\ge2\) output bits. All wires are explicit, \(q\) is polynomially bounded in \(n\), and we measure running time in the bit length of the full input.

Write \(X=C(U_q)\) and \(p_y=\Pr[X=y]\). Shannon entropy is the mean of \(-\log p_y\) when \(y\) is drawn from \(X\). The probability that \(j\) independent outputs all equal \(y\) is \(p_y^j\). Summing over \(y\) gives the collision probability \(M_j\), also called the \(j\)th moment. In bits the entropies are
\[
 H_1(X)=-\sum_{y:p_y>0}p_y\log p_y,\qquad
 M_j(X)=\sum_y p_y^j,\qquad H_j(X)=-\frac{\log M_j(X)}{j-1}\quad(j\ge2).
\]
This normalization gives \(H_j(U_n)=n\) at every order. The entropies lie in \([0,n]\) and are nonincreasing in \(j\). Indeed, draw \(Y\) with law \(X\) and set \(W=p_Y\). Then \(M_j=\mathbb E W^{j-1}\). The power-mean inequality gives \(H_{j+1}\le H_j\) for \(j\ge2\), and Jensen's inequality gives \(H_2=-\log\mathbb E W\le\mathbb E[-\log W]=H_1\).

A promise problem specifies disjoint sets of yes and no inputs. Outside these sets the answer is unspecified. Our promise separates the two verdicts at each order and links adjacent thresholds so that a low verdict persists.

\begin{definition}[Profile and depth]\label{def:profile}
An \(L\)-order profile instance consists of \(C\) and an explicit list of \(L\ge1\) rational pairs \((a_j,b_j)\), with binary numerators and positive binary denominators. For a specified inverse-polynomial gap floor \(g(n)>0\), require
\[
 b_j-a_j\ge g(n)\quad(1\le j\le L),\qquad
 a_j<b_{j+1}\quad(1\le j<L).
\]
Order \(j\) is \emph{high} if \(H_j(X)\ge b_j\) and \emph{low} if \(H_j(X)\le a_j\). Every order must be high or low. The \emph{depth} \(d\) is the number of high orders. The promise problem \(E_L\) accepts odd depth and rejects even depth. Its \emph{high-Shannon restriction} \(E_L^+\) has the additional promise \(H_1(X)\ge b_1\).
\end{definition}

\begin{lemma}\label{lem:prefix}
The high orders are exactly \(1,\ldots,d\).
\end{lemma}
\begin{proof}
If \(j<L\) is low, then \(H_{j+1}\le H_j\le a_j<b_{j+1}\). The promise forces order \(j+1\) low. Thus the high orders form a prefix, possibly empty or the entire list.
\end{proof}

For fixed \(L\) we take \(g(n)=n^{-b}\) with a fixed integer \(b\ge1\). For fixed integers \(e,b\ge1\), \(E_{\rm var}\) allows \(1\le L\le n^e\) with this same floor, and \(E_{\rm var}^+\) also requires high Shannon entropy. Thresholds may lie outside \([0,n]\) unless explicitly restricted. We write \(\Pi\le_m^P\Gamma\) for a deterministic polynomial-time many-one reduction, a map taking yes inputs of \(\Pi\) to yes inputs of \(\Gamma\) and no inputs to no inputs. Hardness for a class means that every problem in it reduces to the given problem. Completeness also requires membership in the class.

\subsection{Relation to single-entropy tests}
At \(L=1\) we ask whether Shannon entropy is high. Goldreich, Sahai and Vadhan~\cite{gsv} proved the corresponding approximation problem complete for non-interactive statistical zero knowledge. Here a prover sends a single message using shared randomness. On yes inputs an efficient simulator can reproduce the randomness and message together with negligible statistical error.

The min-entropy \(H_\infty=-\log\max_y p_y\) depends on the largest output probability alone. Watson~\cite[Theorem 4, author's version]{watson} proved the low min-entropy test complete for the promise class defined by approximate witness counting, even when each output bit depends on at most three input bits. In the archive the same word must meet a different moment inequality at every order. For a single order supplied in binary, min-entropy bounds how far up the sequence we need to go (Corollary~\ref{cor:binary-order}).

Mu et al.~\cite[Definitions 3.7--3.8 and Theorem 3.10, full version]{mnrv} use different orders on the two sides of one promise. On the high side they maximize collision entropy \(H_2\) over distributions within a specified total variation distance (the largest change in probability of an event). On the low side they bound the logarithm of the number of possible outputs. For example, with \(m\) input bits, at most \(3m\) output bits and distance \(m^{-2}\), they obtain completeness for non-interactive statistical zero knowledge under randomized reductions. Our tests use the original distribution on both sides.

An earlier manuscript of the author~\cite{farhat} introduced the parity problem, proved the fixed-order counting result and gave a sampling upper bound at fixed length when the exponents \((j-1)b_j\) are at most logarithmic in \(n\). Allowing the length to grow brings out two distinctions.

\emph{Access to the sampler.}
Two archives can have the same thresholds and full support yet require at least \(2^{n/4}/3\) independent samples to distinguish their parities with probability \(2/3\) (Corollary~\ref{cor:archive-samples}). With the circuit we can test whether the number of seed tuples producing a collision meets a cutoff. An NP query asks whether a polynomial-time test accepts some polynomial-length certificate. Randomness and a parallel batch of NP queries suffice to recover all the verdicts. Together with the encoding this gives completeness for randomized parallel NP computation under bounded-error randomized reductions (Theorem~\ref{thm:random-parallel}).

\emph{Height of the thresholds.}
Keep \(L=\lfloor\sqrt n\rfloor\) and \(g(n)=n^{-3}\). If the probability \(2^{-(j-1)b_j}\) at each upper threshold for \(j\ge2\) is at least \(n^{-c}\) for fixed \(c>0\), sampling suffices for every test after the first. The full problem is then equivalent to the Shannon test under deterministic reductions. Section~\ref{sec:log} proves this for any prescribed polynomial-time computable length \(L(n)\le n^e\) at gap floor \(n^{-(e+2)}\). The polynomial hierarchy allows successively more alternations of existential and universal quantifiers over certificates. At the square-root length and gap \(n^{-3}\), reducing the unrestricted problem deterministically to the capped one would collapse this hierarchy to its second level (Corollary~\ref{cor:height-separation}).

The distinction between zero and a small positive number of witnesses will matter when we try to reverse the counting reduction in Sections~\ref{sec:all-orders} and~\ref{sec:all-query}. We begin with satisfiability in Section~\ref{sec:variable}, where a false predicate contributes no erasures at all.

\section{Encoding a batch of satisfiability queries}\label{sec:variable}
Write \(\ThetaP=\mathrm P^{\mathrm{NP}}_{\parallel}\) for the languages decidable in deterministic polynomial time with one batch of polynomially many \emph{nonadaptive} NP queries. The algorithm writes all its questions before receiving any answers and may then use the entire answer vector. For the relation to sequential queries see Wagner and Beigel~\cite{wagner,beigel}. We take circuit satisfiability (SAT) as the NP oracle.

The archive sampler draws a uniform \(n\)-bit word, which we call the archive, and independently replaces it by \(0^n\) with probability \(w\). Write \(\delta_{0^n}\) for the distribution concentrated at \(0^n\). We measure the change in the law by the total variation distance between distributions \(P,Q\) on a common alphabet,
\[
 \TV(P,Q)=\tfrac12\sum_y |P(y)-Q(y)|.
\]

\begin{theorem}[Public thresholds on a nearly uniform distribution]\label{thm:public-erasure}
The variable-length profile problem \(E_{\rm var}\) and its high-Shannon restriction \(E_{\rm var}^+\) are \(\ThetaP\)-hard under deterministic polynomial-time many-one reductions. The same holds when the prescribed length is \(L=\lfloor\sqrt n\rfloor\). On the images of the reduction, \(n=L^2\), \(L\ge64\) is a multiple of 16, and a circuit using at most \(2n\) fair bits samples
\[
 P_w=(1-w)U_n+w\delta_{0^n},\qquad
 \TV(P_w,U_n)\le 2^{-\sqrt n/4}.
\]
Every word has positive probability. All \(L\) threshold pairs have width exactly half a bit and depend only on \(n\).
\end{theorem}

The \emph{public-threshold archive problem} uses the lengths, sampler form and distance bound in the theorem, with the thresholds specified in the proof. The input gives the circuit but leaves the erasure probability \(w\) unspecified.

\begin{proof}
The parity of a maximum can express decisions about several NP predicates~\cite[Theorems 6.1 and 6.2]{wagnermax}. We first choose a score whose maximum has the desired parity. We then arrange that increasing the maximum by one decreases the depth by one.

\emph{Certifying a score.}
On input \(x\), let \(F_1,\ldots,F_h\) be the query circuits, \(v\) their vector of SAT answers and \(D_x(v)\) the final decision. The polynomial-time computation after the queries gives a Boolean circuit \(D_x\) that we can construct in polynomial time. We may add an ignored unsatisfiable query to ensure \(h\ge1\).

To certify a set \(S\subseteq\{1,\ldots,h\}\), give a satisfying assignment for each \(F_i\) with \(i\in S\). We ask for no evidence about indices outside \(S\). Let \(\chi_S\) be its membership vector and assign \(S\) the score
\[
             2|S|+D_x(\chi_S).
\]
Why multiply by two? If \(v\) has \(k\) ones, the set of all yes answers scores at least \(2k\), whereas every proper subset scores at most \(2(k-1)+1\). Thus the maximum is
\(u=2k+D_x(v)\). This formula also holds for \(k=0\), when only the empty set is certifiable.

For \(j=1,\ldots,2h+1\), let \(A_j\) check a certificate of score at least \(j\). It reads a subset mask and one witness block per query, checks the selected blocks, and evaluates the score. A certificate for \(j+1\) works for \(j\). Consequently the satisfiable circuits form a prefix of length \(u\). Constructing the whole list takes polynomial time and requires no SAT answers.

\emph{Setting the erasure probability.}
Let \(r\) be the common witness length, using ignored bits for padding. Choose the smallest multiple of 16 with \(L\ge\max(64,16r,2h+2)\), and put \(n=L^2\). Extend the list to length \(L-1\) with identically false predicates and give each predicate \(s=L/16\) witness bits. Its acceptance probability \(p_i\) on a uniform witness satisfies
\[
 p_i\ge 2^{-s}\quad(i\le u),\qquad p_i=0\quad(i>u).
\]
We want a single successful witness at position \(i\) to outweigh all possible successes at earlier positions. Put \(D=4(s+1)\) and \(e_i=(L-i)D\). On \(e_1\) independent selector bits, select \(i\) if the first one occurs at bit \(e_i\), counting from one. These disjoint events have probabilities \(2^{-e_i}\), increasing by a factor \(2^D\) at each step.

Erase the archive if a position is selected and its predicate accepts a fresh witness. Otherwise return the archive. The probability of erasure satisfies
\[
 w=\sum_{i=1}^{L-1}2^{-e_i}p_i
 \le\sum_{m=1}^{L-1}2^{-mD}<2^{1-D}.
\]
Every word retains mass at least \((1-w)2^{-n}>0\), and
\(\TV(P_w,U_n)=w(1-2^{-n})\le2^{-L/4}\).
The archive, selector and witness together use \(n+e_1+s\le2n\) bits. By concavity of Shannon entropy, \(H_1(P_w)\ge(1-w)n\), so the first pair \((0,1/2)\) gives a high verdict.

\emph{Locating the last high order.}
Read the list backwards. For \(2\le j\le L\) put \(\gamma_j=j/(j-1)\), \(i=L-j+1\) and \(e=e_i=(j-1)D\). A single word of mass \(2^{-e-s}\) would already contribute \(2^{-j(e+s)}\) to \(M_j\). We therefore choose
\[
      a_j=\gamma_j(e+s)=jD+\gamma_j s,\qquad b_j=a_j+1/2 .
\]
These numbers depend only on \(n\). Consecutive lower endpoints for \(j\ge2\) differ by \(D-s/[j(j-1)]>0\), and \(a_1<b_2\). All endpoints belong to \([0,n]\) since \(LD+2(s+2)\le n\) for \(L\ge64\).

If \(u\ge i\), position \(i\) alone gives \(w\ge2^{-e-s}\). The zero word has at least this mass, so \(H_j\le a_j\).

If \(u<i\), only positions before \(i\) contribute, giving \(w<2^{1-e-D}\). The zero word can also occur in the uniform archive. Since \(n\ge e+D\) and \(D\ge s+4\), its total mass is at most \(w+2^{-n}\le2^{-e-s-2}\). All other words have mass at most \(2^{-n}\). Hence
\[
 M_j(P_w)\le 2^{-j(e+s+2)}+2^{-(j-1)n}
             \le 2^{1-j(e+s+2)} .
\]
For the last inequality we used \(n\ge jD+\gamma_j(s+2)=\gamma_j(e+s+2)\). Now \(j(e+s+2)-1>(j-1)b_j\), so \(H_j>b_j\).

Exactly the last \(u\) orders are low. The depth \(L-u\) has the parity of \(u\), since \(L\) is even, and this is \(D_x(v)\). All lengths and the time to write the circuit and thresholds are polynomial in the source input size.
\end{proof}

\paragraph{Two queries.}
Suppose we accept when exactly one of two circuits is satisfiable. As the number of satisfiable circuits runs through \(0,1,2\), the maximum score runs through \(0,3,4\) and the depth through \(L,L-3,L-4\). Thus the answer changes twice even as the set of available certificates grows. The five score predicates fit into six orders if we use the tagged sampler of Theorem~\ref{thm:all-positive} in place of the archive. The corresponding depths are \(6,3,2\).

\begin{corollary}[Samples alone]\label{cor:archive-samples}
For every \(L\ge64\) divisible by 16 and \(n=L^2\), a decision rule given the public thresholds and at most \(m\) independent sample outputs needs \(m\ge2^{n/4}/3\) to succeed with probability at least \(2/3\) on every archive produced by this construction.
\end{corollary}
\begin{proof}
It suffices to compare two computations that differ only in their final decision. Use one identically false query on \(s-1\) bits, with \(s=L/16\). The mask adds one bit, so \(r=s\) and the construction selects the prescribed \(L\).

With the constant-zero decision the maximum score is zero. We get the uniform distribution and depth \(L\). With the constant-one decision the empty mask certifies score one. Only \(A_1\) is satisfiable, giving depth \(L-1\) and \(0<w\le2^{-e_1}\).

Generate both records using the same uniform word on each draw. They can differ only if the second sampler erases at least once, an event of probability at most \(mw\). Even a randomized rule, run with the same coins on both records, has acceptance probabilities differing by at most \(mw\). Success on both inputs requires a difference of at least \(1/3\). Thus \(m\ge2^{e_1}/3\), and \(e_1=(L-1)(L/4+4)\ge L^2/4\).
\end{proof}

Acharya et al.~\cite{aost} ask how many independent samples suffice to estimate one fixed R\'enyi entropy of an arbitrary finite distribution to a given additive accuracy. Here the rule needs just one bit. The two laws in the proof have the same full support and the same public thresholds, and that bit is different.

\section{Reading a profile from its circuit}\label{sec:count}
A circuit description lets us ask how many inputs give rise to a collision, even when we have little chance of observing one. For \(j\ge2\), the fraction of \(j\)-tuples of seeds on which the outputs agree is exactly \(M_j\). The minus sign in the definition of \(H_j\) matters here. A large fraction certifies \emph{low} entropy. We treat order one separately.

\subsection{Shannon entropy and approximate counting}\label{sec:shannon}
In a non-interactive statistical zero-knowledge proof, prover and verifier share a uniform random string and the prover sends one message. A polynomial-time verifier accepts an honest proof on a yes input with high probability. On a no input every prover has small acceptance probability. On yes inputs a polynomial-time simulator, given the input alone, must generate the joint law of the string and the message up to negligible total variation distance, that is, error eventually smaller than every inverse polynomial in the input length. Write \(\NISZK\) for the class of promise problems with such proofs.

Goldreich, Sahai and Vadhan~\cite[Definition 1.2 and Theorem 1.3, full version]{gsv} proved completeness for \(\NISZK\) of the following problem, called Entropy Approximation (\(\EA\)). Given a circuit sampling \(X\) and a positive integer \(k\), accept if \(H_1(X)>k+1\) and reject if \(H_1(X)<k-1\). We need inclusive inequalities and rational thresholds that may be much closer together.

\begin{lemma}\label{lem:shannon}
The high Shannon test with a specified inverse-polynomial threshold gap is \(\NISZK\)-complete under deterministic polynomial-time many-one reductions.
\end{lemma}
\begin{proof}
Let \(a,b\) be the thresholds. If \(a<0\), every promised input is high. If \(b>n\), every promised input is low. Use fixed yes and no instances of \(\EA\) in these cases. When both conditions hold the promise is empty.

For \(0\le a<b\le n\), concatenate \(R=\max(1,\lceil8/(b-a)\rceil)\) independent copies of \(X\) and put \(k=\lfloor R(a+b)/2\rfloor\). Independence makes the entropy \(R H_1(X)\). The midpoint is at least four bits from either scaled threshold, so rounding it down leaves \(k>0\) and more than a bit of slack on each side. This gives the reduction to \(\EA\).

Conversely, use \((k-1,k+1)\) as the threshold pair for an \(\EA\) instance. The strict inequalities imply the required inclusive ones. If necessary append fixed zero bits to ensure \(n\ge\max(2,q)\). This preserves entropy, meets the seed-length convention and leaves a gap of two bits.
\end{proof}

For a Boolean circuit \(A\) on \(r\) input bits, let \(\#A\) be its number of accepting assignments. In \(\GC\) we are given \(A\) and a positive integer \(K\) in binary, with the promise
\[
 \#A\ge K\quad\text{(large)}\qquad\text{or}\qquad
 \#A<K/2\quad\text{(small)}.
\]
The promise class \(\prSBP\) (small bounded-error probability) admits a counting description. A polynomial-time algorithm produces a witness circuit and a cutoff for each input. Yes inputs have large counts and no inputs have small counts. Thus the large side of \(\GC\) is complete for \(\prSBP\)~\cite[Definition 2 and Observation 3]{watson}. Watson permits cutoff zero, which always gives a large count and can be replaced by a fixed large instance. Exchanging the two answers gives completeness for the complementary class \(\prcoSBP\). Dropping \(\mathrm{pr}\) restricts these classes to total languages. In particular, taking \(K=1\) gives \(\class{NP}\subseteq\class{SBP}\).

\begin{lemma}\label{lem:countup}
Given a promised pair \((a,b)\) for an order \(j\ge2\), the low verdict reduces to the large side of \(\mathrm{GapCount}\). The reduction is uniform and polynomial in the input length, \(j\), and \(1/(b-a)\).
\end{lemma}
\begin{proof}
For \(a<0\) return a fixed small count and for \(b>n\) a fixed large count. As before, the two rules overlap only off the promise. Suppose \(0\le a<b\le n\). Requiring several collisions at once turns the additive entropy gap into a multiplicative gap large enough to absorb rounding.

Take \(T=\max(1,\lceil4/(b-a)\rceil)\). On \(jqT\) bits, test \(T\) independent \(j\)-way collisions and accept if all occur. The number of accepting strings is \(S=2^{jqT}M_j^T\). Put \(u=jqT-T(j-1)a\). Then
\[
 H_j\le a\ \Longrightarrow\ S\ge2^u,\qquad
 H_j\ge b\ \Longrightarrow\ S\le2^{u-T(j-1)(b-a)}\le2^{u-4}.
\]
We always have \(S\ge1\), since all copies may use the same seed. Thus for \(u<0\) we may return a fixed large count. Otherwise use the integer cutoff \(2^{\lfloor u\rfloor}\). A high entropy gives \(S\le2^{u-4}<2^{\lfloor u\rfloor}/2\), and a low entropy meets the cutoff. Since \(u\le jqT\), the cutoff takes at most \(jqT+1\) bits.
\end{proof}

\subsection{The count list}\label{sec:nested}
The low orders form a suffix. Listing their tests from order \(L\) down to order 2 puts the large counts first. Here and below, nesting refers to the answers to the tests. The sets of accepting assignments need have no inclusion relation.

\begin{definition}\label{def:nested}
Let \(\mathcal C_L\) take an explicit list of \(L-1\) \(\GC\) pairs \((A_i,K_i)\). For each pair either \(\#A_i\ge K_i\) (large, G) or \(\#A_i<K_i/2\) (small, S). In addition, the verdict word must be \({\rm G}^s{\rm S}^{L-1-s}\) for some \(0\le s\le L-1\). The list is accepted when \(L-s\) is odd. At \(L=1\) the empty list is accepted. The index \(i=1\) corresponds to entropy order \(L\).
\end{definition}

\begin{theorem}\label{thm:nested}
For every fixed \(L\ge1\), \(E_L^+\le_m^P\mathcal C_L\) by a reduction preserving \(d=L-s\). The construction is uniform for explicitly listed \(L\) and common gap \(g\) with \(1/g\) polynomially bounded. On the full promise, \(E_L\) reduces to the conjunction of one ordinary Shannon Entropy Approximation instance and one instance of \(\mathcal C_L\). If some higher order is high, the Shannon answer is already determined.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:countup} in the order \(L,L-1,\ldots,2\). If Shannon entropy is high, exactly \(s=L-d\) counts are large, as required.

For the full problem, also form the \(\EA\) instance of Lemma~\ref{lem:shannon}. One small count suffices to force high Shannon entropy by Lemma~\ref{lem:prefix}. If all \(L-1\) counts are large, the list accepts because \(L-s=1\). In this case the Shannon test distinguishes depth one from depth zero. This includes \(L=1\), when the list is empty. Taking the conjunction therefore works in every case.

Both reductions respect equality at the entropy thresholds. For gap floor \(g\), the collision circuits together use \(O((1+1/g)L^2)\) copies of the sampler, by summing \(j\max(1,\lceil4/g\rceil)\) over the higher orders.
\end{proof}

\subsection{One randomized batch of NP queries}\label{sec:random-batch}
In a two-message Arthur--Merlin proof, Arthur sends a uniform public challenge and Merlin replies. A polynomial-time verifier checks the pair. Over the challenge, the probability that \emph{some} reply passes is at least \(2/3\) on yes inputs and at most \(1/3\) on no inputs. Write \(\prAM\) for this promise class and \(\prcoAM\) for its complement. Once the challenge is fixed, existence of a passing reply is an NP question~\cite[Section 1.3]{babai}.

The interactive counterpart of \(\NISZK\), denoted by \(\class{SZK}\), allows an exchange of messages with statistical simulation of the verifier's view. We use
\(\NISZK\subseteq\class{SZK}\subseteq\prAM\cap\prcoAM\)
in the promise setting~\cite[proof of Theorem 1.5, full version]{gsv}, \cite[Corollary 4.5]{sv}. Thus the Shannon test has an Arthur--Merlin proof in either direction.

For counts we need only \(\prSBP\subseteq\prAM\). For languages the inclusion follows from B\"ohler, Gla{\ss}er and Meister~\cite[Theorem 26 and Corollary 27]{bgm}. Watson explains the connection with proving lower bounds on set size~\cite[Section 1]{watson}. We spell out why the promise suffices. Given \((A,K)\), take all ordered eight-tuples of accepting assignments, allowing repetitions, and append three free bits to each tuple. This gives \(8(\#A)^8\) strings. Let \(m=\lfloor\log_2 K^8\rfloor\). Arthur chooses a uniform binary matrix and an independent uniform offset defining an affine map from these strings to \(m\) bits, with arithmetic modulo two. Merlin must supply a set member mapped to zero.

Two distinct strings have independent uniform images. The matrix sends their nonzero difference to a uniform vector, while the offset makes the first image independently uniform. The number of members mapped to zero therefore has mean \(\mu=8(\#A)^8/2^m\) and variance at most \(\mu\). For a large count, \(\mu\ge8\), so Chebyshev's inequality bounds the probability of no such member by \(1/\mu\le1/8\). For a small count, \(\mu<1/16\), so the probability of even one is less than \(1/16\). This gives the claimed promise protocol.

Write \(\BPTheta\) for the promise problems decided with error at most \(1/3\) by drawing polynomially many fair bits \(R\) and testing a total language \(T(x,R)\) in \(\ThetaP\). A bounded-error randomized many-one reduction here produces one target instance. On a promised source input, the target must be promised for every random tape and must give the correct answer with probability at least \(2/3\).

\begin{theorem}\label{thm:random-parallel}
The variable-length problem and its high-Shannon restriction are complete for \(\BPTheta\) under bounded-error randomized many-one reductions. Completeness holds at \(L=\lfloor\sqrt n\rfloor\) and on the public-threshold archives of Theorem~\ref{thm:public-erasure}, with the sampler given by its circuit.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:nested}. Use the proof for a large count at each higher order. For the full problem also test for high Shannon entropy. For each component draw an odd number \(a\ge18\ln(6L)\) of independent challenges, taking \(a=O(\log(2L))\). All the questions about existence of replies can be issued at once.

Take the majority answer for each component. A single answer is correct with probability at least \(2/3\), so Hoeffding's inequality bounds the error of a majority by \(e^{-a/18}\le1/(6L)\). With probability at least \(5/6\) all the answers are right, by a union bound over at most \(L\) components. Accept if Shannon entropy is high and \(L-s\) is odd, where \(s\) counts the large answers. The restriction supplies the Shannon verdict, and at \(L=1\) we take \(s=0\).

To obtain a total language on input and coins, first reject malformed encodings and gaps below the floor. All remaining tests have polynomial size, and the rule returns a bit even for inconsistent answers.

For hardness, let \(T(x,R)\) witness membership of the source problem in \(\BPTheta\). Draw \(R\) and apply Theorem~\ref{thm:public-erasure} to the total language \(T\) at \((x,R)\). For every \(R\) the output is a promised public-threshold archive with high Shannon entropy and answer \(T(x,R)\). The reduction inherits the source success probability of at least \(2/3\). To reduce the error further, take a majority of independent tests for \(T\) in a single larger batch before constructing the archive.
\end{proof}

\paragraph{A deterministic upper bound with high Shannon entropy.}
In \(\class{PP}\), a polynomial-time probabilistic machine accepts with probability strictly greater than \(1/2\) exactly on yes inputs. The test \(\#A\ge K\) gives a total extension of \(\GC\) in this class. For \(1\le K\le2^r\), use a selector bit. On one branch run \(A\), and on the other accept exactly \(2^r-K+1\) of the \(r\)-bit assignments. The sum exceeds \(2^r\) precisely at the desired cutoff. For \(K>2^r\) always reject.

For \(E_{\rm var}^+\) these comparisons give a truth-table reduction, a single nonadaptive batch with polynomial-time processing. By Fortnow and Reingold~\cite{fortnowreingold}, \(\class{PP}\) is closed under such reductions, so a \(\class{PP}\) language agrees with \(E_{\rm var}^+\) on its promise.

A deterministic reduction \(E_{\rm var}\le_m^P E_{\rm var}^+\) would therefore put \(\NISZK\) in promise \(\class{PP}\), since \(L=1\) already gives the Shannon problem. Bouland et al.~\cite[Theorem 1.1, full version]{bch} constructed an oracle relative to which even \(\NISZK\) contains problems outside unbounded-error randomized computation, where any positive advantage over random guessing suffices. The deterministic comparison without an oracle remains open.

\section{When collisions can be seen by sampling}\label{sec:log}
An entropy gap of half a bit can separate two exponentially small collision probabilities. We cap the \emph{collision exponent} \((j-1)b_j\) at \(c\log_2 n\). This guarantees probability at least \(n^{-c}\) at the upper threshold. The actual probability on a high input may be much smaller.

\begin{theorem}\label{thm:log}
Fix \(c>0\), an integer \(e\ge1\), and a polynomial-time computable schedule \(1\le L(n)\le n^e\). Use gap floor \(g(n)=n^{-(e+2)}\). On profiles of length exactly \(L(n)\) with
\[
     (j-1)b_j\le c\log_2 n \qquad (2\le j\le L(n)),
\]
odd depth is \(\NISZK\)-complete under deterministic polynomial-time many-one reductions. Hardness holds with dyadic thresholds (rationals with power-of-two denominators). Under the high-Shannon promise, bounded-error polynomial-time sampling decides the problem.
\end{theorem}
\begin{proof}
\emph{Estimating the higher moments.}
As before, an order with \(a_j<0\) is high on the promise, and one with \(b_j>n\) is low. For each remaining order put \(v_j=2^{-(j-1)b_j}\) and \(u_j=2^{-(j-1)a_j}\). We have to distinguish \(M_j\le v_j\) from \(M_j\ge u_j\). The cap gives \(v_j\ge n^{-c}\), so
\[
 u_j-v_j=v_j(2^{(j-1)(b_j-a_j)}-1)
       \ge n^{-c}(\ln2)(j-1)g(n)
       \ge \eta,\qquad
 \eta=\tfrac12 n^{-(\lceil c\rceil+e+2)} .
\]
Compute \(u_j\) and \(v_j\) to within \(\eta/8\). For example, split each exponent into its integer and fractional parts, shift by the integer part and use the exponential series on the bounded remainder. The exponents have magnitude at most \(nL\), and polynomially many bits of precision suffice.

For each \(j\), estimate \(M_j\) by the fraction of collisions in \(O(\eta^{-2}\log(20L))\) independent trials of \(j\) samples each. By Hoeffding's inequality we can choose the absolute constant so that the estimate is within \(\eta/4\) except with probability \(1/(10L)\) or less. The true midpoint is at least \(\eta/2\) from either promised range. Thus comparison with the computed midpoint gives the right answer whenever the estimate is this accurate. A union bound gives all higher verdicts simultaneously with probability at least \(9/10\). The total number of circuit evaluations is polynomial.

\emph{Including order one.}
By Lemma~\ref{lem:prefix}, odd depth requires high Shannon entropy and an even number of high orders among \(2,\dots,L\). Together these conditions suffice. The second holds automatically for \(L=1\). When high Shannon entropy is promised, the preceding sampling procedure therefore decides the problem.

In general use the proof from Lemma~\ref{lem:shannon} for the first condition. Give the verifier independent public coins to check the second by sampling. On yes inputs both checks pass with high probability. On no inputs either the Shannon proof has small acceptance probability against every prover or the sampling check itself is unlikely to pass. The simulator appends independent coins to the simulated Shannon transcript. This preserves its statistical error. Independent repetition with majority makes the decision errors negligible, and the error of the product simulator is at most the sum of the simulation errors.

\emph{Hardness at a prescribed length.}
We want only the first verdict to vary. Since the cap forces \(b_L\) to be small for long lists, we put the Shannon source on a rare branch. Its entropy will still determine the first verdict, but even its largest possible contribution will fit below the later thresholds.

Take an \(\EA\) instance \(X,k\) with \(r\) output bits. If \(k>r\), any promised instance is low, and we may replace it by a fixed low instance with \(k\le r\). Choose \(n\) polynomially large, at least the source encoding length and \(r+1\), with
\[
 n\ge32,\qquad c\log_2 n\ge2,\qquad (e+1)\log_2 n+5\le n .
\]
All three conditions hold above a constant depending only on \(c,e\). Evaluate the schedule at this \(n\) and put
\[
 L=L(n),\quad K=2^{\lceil\log_2 L\rceil},\quad
 w=\lceil\log_2(16Ln)\rceil,\quad \theta=2^{-w}.
\]
We have \(L\le K<2L\), \(w\le n\), and \(1/(32Ln)<\theta\le1/(16Ln)\). Integer bit lengths and comparisons suffice to compute the ceilings.

Use \(w\) fresh bits to choose the rare branch with probability \(\theta\). On that branch output a copy of \(X\) with a leading one. Otherwise output a fixed word with a leading zero. Pad both branches with zeros to obtain an \(n\)-bit sampler \(Y\). The tag reveals the branch, so Shannon entropy is the entropy of the branch choice plus \(\theta H_1(X)\). Equivalently,
\[
 H_1(Y)=\theta\big(H_1(X)+w+R_\theta\big),\qquad
 R_\theta=\frac{(1-\theta)(-\ln(1-\theta))}{\theta\ln2}.
\]
The bounds \(\theta\le-\ln(1-\theta)\le\theta/(1-\theta)\), \(\theta\le1/4\) and \(2/3<\ln2<3/4\) give \(1\le R_\theta\le3/2\). We can thus replace \(R_\theta\) in the threshold calculation by the dyadic midpoint \(5/4\), with error at most \(1/4\). Set
\[
 u=\theta(w+k+5/4),\qquad (a_1,b_1)=(u-\theta/2,u+\theta/2).
\]
For \(H_1(X)>k+1\) we get \(H_1(Y)>u+3\theta/4\), and for \(H_1(X)<k-1\) we get \(H_1(Y)<u-3\theta/4\). The first order retains the source verdict.

Both \(H_1(Y)\) and \(b_1\) are at most
\(\theta(w+r+2)\le(2n+2)/(16Ln)\le1/(4L)\).
Use \((a_j,b_j)=(1/K,2/K)\) at every higher order. Since \(1/K>1/(2L)\), monotonicity makes all of them low and the first adjacency holds. The remaining pairs are identical and satisfy \((j-1)b_j<2\le c\log_2 n\). The first gap is \(\theta>1/(32n^{e+1})\ge n^{-(e+2)}\), and the later gaps \(1/K\) also meet the floor. These dyadic pairs take \(O(L\log n)\) bits in all. The circuit has polynomial size, and its depth is one on high inputs and zero on low inputs.
\end{proof}

The same upper bound applies when the input explicitly lists any \(1\le L\le n^e\). Choosing one admissible schedule gives hardness for that version as well.

Recall that \(\class{coNP}\) consists of complements of NP languages. If the polynomial hierarchy collapses to its second level, every language in it can be expressed by two blocks of quantifiers over polynomial-length certificates, existential then universal, followed by a polynomial-time check.

\begin{corollary}\label{cor:height-separation}
At exactly \(L(n)=\lfloor\sqrt n\rfloor\) and gap floor \(n^{-3}\), the full problem with \((j-1)b_j\le c\log_2 n\) for \(j\ge2\), for any fixed \(c>0\), reduces deterministically to the unrestricted problem. If the polynomial hierarchy does not collapse to its second level, the reverse reduction does not exist.
\end{corollary}
\begin{proof}
The identity map gives the forward reduction. By Theorem~\ref{thm:log} with \(e=1\), the capped problem is \(\NISZK\)-complete. Theorem~\ref{thm:public-erasure} makes the unrestricted problem \(\ThetaP\)-hard, hence \(\class{coNP}\)-hard. A reverse reduction would give every \(\class{coNP}\) language a \(\prAM\) proof on all inputs, so \(\class{coNP}\subseteq\class{AM}\). Boppana, H{\aa}stad and Zachos~\cite{bhz} showed that this suffices for the stated collapse.
\end{proof}

The archive construction illustrates how far the last threshold can be from the cap. There \(b_L\ge LD\) with \(D=L/4+4\), so \((L-1)b_L\) grows faster than \(\log n\).

\section{Which tests are already hard at fixed length?}\label{sec:fixed}
We now fix the number of orders and return to the inverse-polynomial gap floor of Section~\ref{sec:family}. The Shannon test is \(\NISZK\)-complete by Lemma~\ref{lem:shannon}. For \(j\ge2\), Lemma~\ref{lem:countup} turns a low entropy test into a large count. To go back, we collect the accepting seeds at one output and give every rejecting seed its own output. The construction for a fixed order and its extension to adjacent orders are from the author's earlier manuscript~\cite{farhat}. We give the argument because the parity of the active order determines which answer the profile accepts.

\begin{theorem}\label{thm:fixed}
For each fixed integer \(j\ge2\), deciding low versus high \(H_j\) under an additive threshold promise is \(\prSBP\)-complete, already with \(b-a=1/2\) and with feasible thresholds \(0\le a<b\le n\) satisfying \((j-1)b\ge n-4\). For any fixed \(L\ge j\), the reduction extends to promised \(E_L\) instances. Every earlier order is high, every later order is low, and depth is \(j-1\) on a large input and \(j\) on a small one.
\end{theorem}
\begin{proof}
Membership follows from Lemma~\ref{lem:countup}. For hardness take a promised \(\GC\) input \((A,K)\) on \(r\) bits. When \(K>2^r\) the count is necessarily small, so substitute an always-rejecting one-bit circuit with cutoff one. If \(r=0\), add one ignored bit and double the cutoff. We can now assume \(r\ge1\) and \(1\le K\le2^r\).

\emph{Separating the two contributions.}
Require \(r'=2r+8\) fresh bits to be zero as well as requiring acceptance by \(A\). On \(B=r+r'\) bits the resulting acceptance probability is \(p=\#A\,2^{-B}\). Write \(P=K2^{-B}\) and \(s=B-\log K\), so \(P=2^{-s}\). Large inputs have \(p\ge P\), small inputs have \(p<P/2\), and \(p\le2^{-r'}\) in either case.

We shall spread the rejecting mass thinly enough that its contribution to \(M_j\) is at most \((P/2)^j\). Add ignored bits until the seed length \(q\) is the least integer at least \(B\) with
\((j-1)q\ge j(s+1)\). This choice leaves \(p\) unchanged. We have \(q\le2B+2\), and the condition can be tested exactly as
\(2^{(j-1)q}K^j\ge2^{j(B+1)}\).

On acceptance output \(0^{q+1}\). On rejection output \(1\Vert z\), the bit one followed by the entire \(q\)-bit seed \(z\). Thus \(n=q+1\). Each tagged word in the support has mass \(2^{-q}\), so for \(i\ge2\)
\begin{equation}
 M_i=p^i+(1-p)2^{-(i-1)q}. \label{eq:tagmoment}
\end{equation}
Watson's min-entropy reduction also concentrates accepting inputs at a distinguished word and spreads the remaining probability over many outputs~\cite[Claim 7, author's version]{watson}. For a finite order we need the second term of~\eqref{eq:tagmoment} as well.

\emph{Choosing the active pair.}
A word of mass \(P\) supplies an upper bound on the entropy. We denote this bound by \(S_0\). To obtain rational endpoints compute \(\lambda=\lfloor\log_2(K^8)\rfloor/8\) from the bit length of \(K^8\) and take
\[
  a=\frac{j(B-\lambda)}{j-1},\qquad b=a+\tfrac12,\qquad S_0=\frac{js}{j-1}.
\]
Since \(0\le\log K-\lambda<1/8\), we have \(S_0\le a\le S_0+1/4\). Our choice of \(q\) gives \(b\le q-1/4\). For a large count, \(M_j\ge P^j\) implies \(H_j\le S_0\le a\). For a small count, the first term of~\eqref{eq:tagmoment} is less than \(2^{-j}P^j\) and the second is at most \(2^{-j}P^j\). Their sum gives \(H_j>S_0+1>b\).

For the scale of the threshold, \((j-1)b\ge js\). When \(q=B\), \(js\ge2(B-r)\ge B\). Otherwise minimality gives
\(n<j(s+1)/(j-1)+2\le2s+4\).
In either case \((j-1)b\ge n-4\).

\emph{Fixing the other verdicts.}
Every atom has mass at most \(2^{-r'}\), and the sampler has at most \(2^q\) distinct outputs, one per possible seed. Hence all entropies, including Shannon's, lie in \([r',q]\). Take \((0,1/2)\) before order \(j\) and \((q+1/4,q+3/4)\) after it. All pairs lie in \([0,n]\) and meet the gap and adjacency conditions. The only variable verdict is at \(j\), giving depths \(j-1\) and \(j\) as claimed.
\end{proof}

The number of circuit copies in Lemma~\ref{lem:countup} grows with \(j\). When the input gives \(j\) in binary, the largest output probability lets us stop at a much smaller order.

\begin{corollary}\label{cor:binary-order}
Suppose the single integer order \(j\ge2\) is supplied in binary. With a half-bit gap, the low-entropy verdict is \(\prSBP\)-complete and the high-entropy verdict is \(\prcoSBP\)-complete. The same holds if the gap has a specified inverse-polynomial lower bound.
\end{corollary}
\begin{proof}
Let \(g=b-a\) and \(k=1+\lceil4n/g\rceil\). For \(j\le k\), use Lemma~\ref{lem:countup} directly. For \(j>k\), let \(H_\infty=-\log\max_x p_x\le n\) be the min-entropy. Then
\[
 H_\infty\le H_j\le H_k\le\frac{k}{k-1}H_\infty .
\]
Indeed, \(M_j\le(\max_xp_x)^{j-1}\), and retaining the largest term alone gives \(M_k\ge(\max_xp_x)^k\). The middle inequality is monotonicity. This is the classical case of the comparison in Liu~\cite[Eq.~(5)]{liu}.

Thus \(0\le H_k-H_j\le n/(k-1)\le g/4\). Replace \(j\) by \(k\) and the pair by \((a+g/4,b)\). A low input stays low and a high input stays high. The gap is still \(3g/4\), so the counting reduction uses polynomially many copies in both branches. Order two in Theorem~\ref{thm:fixed} already gives hardness in each direction by exchanging the answers.
\end{proof}

For each fixed \(j\ge2\), and for the binary order, the high verdict is \(\class{coNP}\)-hard. An \(\class{SZK}\) protocol for either verdict would place the high verdict in \(\prAM\)~\cite[Corollary 4.5]{sv}. This would give \(\class{coNP}\subseteq\class{AM}\) and collapse the polynomial hierarchy to its second level~\cite{bhz}. The bound \((j-1)b\ge n-4\) explains why Theorem~\ref{thm:log} excludes these instances for large \(n\).

\subsection{The first two strict increases}\label{sec:levels}
\begin{theorem}\label{thm:levels}
Write \(<_m^P\) for a reduction in one direction with none in the reverse direction. There are reductions \(E_L\le_m^P E_{L+1}\) at every fixed length \(L\ge1\). \(E_1\) is \(\NISZK\)-complete, and \(E_2\) is in \(\prAM\) and is \(\prSBP\)-hard. Every fixed \(E_L\), \(L\ge3\), is both \(\prSBP\)-hard and \(\prcoSBP\)-hard. If the polynomial hierarchy does not collapse to its second level, then
\[
 E_1<_m^P E_2<_m^P E_3 .
\]
Under the same hypothesis no fixed \(E_L\) with \(L\ge3\) is in \(\prAM\) or in \(\prcoAM\).
\end{theorem}
\begin{proof}
To preserve depth, append an order that is always low. Take the pair \((t,t+1)\) with \(t=\max(n,\lceil a_L\rceil)\). Then \(a_L<t+1\). If all original thresholds are required to lie in \([0,n]\), append two fixed zero bits to the sampler and use \((n,n+1)\). The entropies are unchanged and the gap floor can only decrease. This gives all the forward reductions. Lemma~\ref{lem:shannon} settles \(L=1\).

At \(L=2\) we accept precisely when \(H_1\) is high and \(H_2\) is low. Both tests admit \(\prAM\) proofs by Lemmas~\ref{lem:shannon} and~\ref{lem:countup} and the containments in Section~\ref{sec:random-batch}. Reduce the error of each proof by repetition, send both independent challenges and require both proofs to pass. On a no input, for at least one component few challenges admit any accepting reply. Seeing the other challenge cannot change that set.

Theorem~\ref{thm:fixed} at \(j=2\) gives depth one for a large count and two for a small count. Hence every \(E_L\) with \(L\ge2\) is \(\prSBP\)-hard. At \(j=3\) the depths are two and three, so every \(E_L\) with \(L\ge3\) is also \(\prcoSBP\)-hard.

Since \(\class{NP}\subseteq\class{SBP}\), membership of any \(E_L\) with \(L\ge2\) in \(\prcoAM\) would imply \(\class{NP}\subseteq\class{coAM}\), equivalently \(\class{coNP}\subseteq\class{AM}\). For \(L\ge3\), membership in \(\prAM\) would give the same containment by the other hardness result. Either implication forces the collapse of Boppana, H{\aa}stad and Zachos~\cite{bhz}. In particular, \(E_2\le_m^P E_1\) would put \(E_2\) in \(\prcoAM\), and \(E_3\le_m^P E_2\) would put \(E_3\) in \(\prAM\).
\end{proof}

At each later order the single active test repeats one of these two possibilities. To obtain hardness bounds that depend on \(L\), we next let several counts vary together.

\section{Which lists of counts can one sampler realize?}\label{sec:all-orders}
Theorem~\ref{thm:nested} gives a counting circuit for each higher order of a sampler. Reversing that reduction would require us to realize several count comparisons in the moments of a single law. We first ask how much we can learn from individual verdicts, then consider what changes when we can build the counting circuits into the sampler.

\subsection{Verdict queries and the first converse}
Assume that Shannon entropy is high. Read the counts from order \(L\) down to 2, writing G for large and S for small. Read the entropies in the opposite direction, starting with order one, writing H for high and L for low. For example, GS gives a low third order and a high second order, hence HHL. The table gives all possibilities for \(2\le L\le4\).
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}\toprule
\(L\)&Count word&Entropy word&\(d\)&Accept\\ \midrule
2 & S & HH & 2 & no\\
  & G & HL & 1 & yes\\ \midrule
3 & SS & HHH & 3 & yes\\
  & GS & HHL & 2 & no\\
  & GG & HLL & 1 & yes\\ \midrule
4 & SSS & HHHH & 4 & no\\
  & GSS & HHHL & 3 & yes\\
  & GGS & HHLL & 2 & no\\
  & GGG & HLLL & 1 & yes\\
\bottomrule\end{tabular}
\end{center}

An adaptive algorithm may use one verdict to choose its next question.

\begin{proposition}\label{prop:queries}
On a legal list, at most \(\lceil\log_2 L\rceil\) adaptive verdict queries suffice to recover \(s\), hence its required parity. This is optimal for deterministic algorithms with access only to individual verdicts, even for parity alone. Nonadaptive verdict access requires \(L-1\) queries in that model. On a full profile, a mixed search uses at most \(\lceil\log_2(L+1)\rceil\) verdict queries in total and at most one Shannon query.
\end{proposition}
\begin{proof}
A query at position \(i\) asks whether \(s\ge i\). Start with \([a,b]=[0,L-1]\) as the interval of possible values. While \(a<b\), ask at \(i=\lfloor(a+b+2)/2\rfloor\). Keep \([i,b]\) on a large answer and \([a,i-1]\) on a small one. Each step leaves at most half the candidates, rounded up.

Conversely, every leaf of a deterministic comparison tree describes an interval, since each answer imposes an upper or a lower bound. An interval containing two consecutive values cannot have constant parity. Thus even a tree that reports only parity needs at least \(L\) leaves. For nonadaptive access, omitting position \(i\) leaves \(s=i-1\) and \(s=i\) indistinguishable. Querying all \(L-1\) positions suffices, including when the list is empty.

For a full profile search instead for \(d\) in \([0,L]\). The question \(d\ge j\) asks whether order \(j\) is high. For \(j\ge2\) this is a small count, and for \(j=1\) it is the Shannon test. With the same midpoint rule, the latter question arises only on \([0,1]\). These lower bounds concern access to individual verdicts alone. They give no running-time bound for algorithms that can inspect the circuits.
\end{proof}

At length three only the word GS is rejected. We can dispense with the nesting promise for this particular difference of two tests. Two independently promised inputs may have any of the four possible pairs of verdicts. Write \(\equiv_m^P\) for reductions in both directions.

\begin{proposition}\label{prop:pair}
Write \(\overline{\Pi}\) for a promise problem with the yes and no sides exchanged. The high-Shannon restriction \(E_2^+\) is \(\prSBP\)-complete. Let \(\mathcal D\) take two independent promised GapCount inputs \(A,B\) and accept exactly when \(A\) is large and \(B\) is small. Under promise-preserving many-one reductions,
\[
 \overline{\mathcal C_3}\ \equiv_m^P\ \mathcal D,\qquad
 \overline{E_3^+}\ \le_m^P\ \mathcal D .
\]
\end{proposition}
\begin{proof}
The one-count list \(\mathcal C_2\) accepts a large count. Theorem~\ref{thm:nested} gives membership of \(E_2^+\) in \(\prSBP\), and Theorem~\ref{thm:fixed} at \(j=2\) gives hardness with high Shannon entropy. For length three, passing a nested list unchanged to \(\mathcal D\) recognizes the complement of \(\mathcal C_3\).

For the converse we want the first verdict to be large whenever either original count is large. Write \(a=\#A,\ b=\#B\) and let the cutoffs be \(K_A,K_B\). Build \(U\) with
\[
 \#U=K_B^2a^2+K_A^2b^2,\qquad K_U=K_A^2K_B^2 .
\]
Dividing by \(K_U\) gives the sum of the squares of the two count-to-cutoff ratios. One ratio at least one suffices for a large count. If both are below \(1/2\), the sum is strictly below \(1/2\), as required for a small count.

To square a count require two independent accepting assignments. To multiply by an integer require an additional index below that integer. A selector bit chooses the summand, with unused bits forced to zero so that padding introduces no multiplicity. All bit lengths are polynomial. The list \((U,B)\) is nested and equals GS exactly when \(A\) is large and \(B\) is small. Finally, complement the reduction for \(E_3^+\) in Theorem~\ref{thm:nested} and compose.
\end{proof}

\subsection{A construction for small counts with few witnesses}
The selector in Section~\ref{sec:variable} gives later positions more weight. A false SAT predicate contributes nothing, whatever its weight. A small count, however, may still have many witnesses. A late position could then contribute more mass than the first large count we are trying to detect.

We measure the contribution of each position by its selection probability times its acceptance probability. Let \(z\) be the contribution at the first position when its count equals the cutoff. We allow the ordinary factor-two promise there. We bound the \emph{sum} of the remaining small contributions by \(z/16\), dividing this allowance equally among those positions.

\begin{theorem}\label{thm:all-positive}
Let \(L\ge3\) be an integer, set \(k=L-1\), and let \(A_1,\ldots,A_k\) be Boolean circuits. For \(1\le i\le k\), circuit \(A_i\) has \(r_i\ge0\) input bits, integer cutoff \(1\le K_i\le2^{r_i}\), acceptance probability \(p_i=\#A_i/2^{r_i}\) and cutoff density \(\pi_i=K_i/2^{r_i}\). Set
\[
 \begin{aligned}
 s&=\max\bigl(4,\max_i(r_i-\lfloor\log_2 K_i\rfloor)\bigr),
 &D&=4(s+1),\\
 e_i&=(L-i)D\quad(1\le i\le k),
 &z&=2^{-e_1}\pi_1 .
 \end{aligned}
\]
In every position a large verdict means \(p_i\ge\pi_i\). At position one a small verdict means \(p_1<\pi_1/2\). At \(i\ge2\) a small verdict requires \(2^{-e_i}p_i\le z/[16(k-1)]\).
On any list with a prefix of \(u\) large counts followed by small counts, a single deterministic construction gives a high-Shannon sampler of depth \(L-u\), with rational threshold widths at least \(1/2\). The selector and the uniform filler each use \(O(L(s+1))\) bits. The reduction is polynomial time in the entire explicitly listed input, uniformly in \(L\).
\end{theorem}
\begin{proof}
By the choice of \(s\), every \(\pi_i\ge2^{-s}\). For \(i\ge2\) the small-side condition implies \(p_i<\pi_i/2\), since \(e_1-e_i\ge D\).

\emph{Separating the distinguished word from the uniform outputs.}
On \(e_1\) selector bits choose \(i\) when the first one occurs at bit \(e_i\). Run \(A_i\) on fresh uniform witness bits. If it accepts, output one fixed word with a leading zero. In every other case, including failure to select a position, output a leading one followed by an independent uniform string of \(v=LD+2s+8\) bits. The leading bits keep the two supports disjoint, so the distinguished word has mass \(w\) and the moments are
\[
 w=\sum_{i=1}^k2^{-e_i}p_i,\qquad
 M_j=w^j+(1-w)^j2^{-(j-1)v}\quad (2\le j\le L).
\]
The selector probabilities sum to less than \(1/2\), and each uniform output has mass at most \(2^{-v}\). The min-entropy is therefore at least one, giving \(H_1\ge1\). Take \((a_1,b_1)=(0,1)\).

\emph{Choosing thresholds.}
For each higher order write \(\gamma_j=j/(j-1)\) and \(i=L-j+1\), so \(e_i=(j-1)D\). For \(2\le j<L\) the common density bound \(2^{-s}\) suffices. Set
\[
 a_j=\gamma_j(e_i+s)=jD+\gamma_j s,\qquad b_j=a_j+1 .
\]
Order \(L\) must distinguish a large first count from one just below half its cutoff. Here we use the actual cutoff density. Take
\[
 \lambda=\lfloor\log_2(K_1^8)\rfloor/8,\qquad
 a_L=\gamma_L(e_1+r_1-\lambda),\qquad b_L=a_L+1/2 .
\]
For \(c=\gamma_L\log_2(1/z)\) we have \(c\le a_L<c+\gamma_L/8\).

The interior lower endpoints increase by \(D-s/[j(j-1)]>0\) at each step. At the last step \(a_L\ge LD>(L-1)D+\gamma_{L-1}s\). This is the only comparison between higher orders when \(L=3\). Finally, \(r_1-\lambda<s+1/8\) and \(\gamma_L\le3/2\) give \(b_L<v\). Thus the pairs fit in the output range and satisfy adjacency and the required widths.

\emph{Orders \(2,\ldots,L-1\).}
Fix \(j\) and the corresponding \(i\ge2\). If some \(i'\ge i\) is large, its contribution gives \(w\ge2^{-e_i-s}\), hence \(M_j\ge2^{-(j-1)a_j}\). The order is low.

Otherwise all positions from \(i\) onwards contribute at most \(z/16\) together. The geometric sum of the earlier selector weights is at most \(2^{1-e_i-D}\). Since \(z\le2^{-e_i-D}\) and \(D\ge s+4\), we get \(w\le2^{-e_i-s-2}\). Also \(v\ge\gamma_j(e_i+s+2)\), so
\[
 M_j\le 2\cdot 2^{-j(e_i+s+2)}\le2^{-(j-1)b_j}.
\]
The order is high. Thus each of these orders detects whether a large count occurs at or after its position.

\emph{Order \(L\).}
A large first count gives \(w\ge z\) by definition. Any later large count gives the same bound because \(e_1-e_i\ge D>s\). In either case \(H_L\le c\le a_L\).

If every count is small, the first contributes less than \(z/2\) and the others together at most \(z/16\). Hence \(w<9z/16\). We have \(9/16<2^{-3/4}\). Also \(z\ge2^{-(e_1+s)}\) and the choice of \(v\) give \(2^{-(L-1)v}\le z^L2^{-L-3}\). Combining these estimates gives
\[
 M_L< (9/8)\,z^L 2^{-3L/4}
       < z^L 2^{-L/8-(L-1)/2}\le2^{-(L-1)b_L}.
\]
The middle inequality uses \(9/8<2^{L/8+1/2}\), and the last allows for rounding \(a_L\) and adding half a bit. Thus order \(L\) is high exactly when all counts are small. On a prefix of \(u\) large counts the low orders are precisely the last \(u\).

\emph{Uniformity.}
The bit length of \(K_1^8\) supplies the rounded logarithm. All remaining threshold calculations are rational and give \(L\) pairs of polynomial total bit length. Since at most one predicate is selected, the circuits may share \(\max_i r_i\) witness bits. Computing which selector prefixes consist entirely of zeros takes \(O(e_1)\) gates. Before padding there are \(e_1+\max_i r_i+v\) seed bits and \(v+1\) output bits. Append fixed zero bits if needed to make the output at least as long as the seed. Up to the cost of encoding the wires, the gate count is linear in their lengths and the sum of the input circuit sizes.
\end{proof}

The Boolean hierarchy over NP organizes languages obtained by Boolean operations on NP languages~\cite{caibh}. We use the following convention for its levels \(\mathrm{BH}_k(\mathrm{NP})\). Level one is NP. From an odd level take differences with an NP language to obtain the next level, and from an even level take unions with an NP language. The prefix \(\mathrm{co}\) denotes complements.

\begin{corollary}\label{cor:all-bh}
For each fixed \(L\ge3\), \(E_L^+\) and \(E_L\) are hard under deterministic polynomial-time many-one reductions for
\[
 \begin{cases}
   \mathrm{BH}_{L-1}(\mathrm{NP}), & L\text{ even},\\
   \mathrm{coBH}_{L-1}(\mathrm{NP}), & L\text{ odd}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
We first describe level \(k\) by nested NP languages \(N_1\supseteq\cdots\supseteq N_k\), accepting when an odd number contain the input. This description is exact at level one. Appending a nested predicate reverses the answer just on its members, where all \(k\) old predicates hold. It therefore takes a difference for odd \(k\) and a union for even \(k\).

Conversely, to perform the prescribed operation with any \(A\in\mathrm{NP}\), replace each \(N_i\) by \(N_i\cup A\) and append \(A\). The languages remain nested and in NP. On \(A\) all \(k+1\) predicates hold, while outside \(A\) the old parity is unchanged. This proves the description by induction.

This also gives the recursive difference definition in Beigel~\cite[Definition 3.1]{beigel}. On a nested list, odd parity means membership in \(N_1\setminus(N_2\setminus(\cdots\setminus N_k))\). For arbitrary sets in this expression, intersecting each set with its predecessors makes the list nested without changing the answer, since the first failed test decides the expression.

Take \(k=L-1\) and represent the predicates by satisfiability circuits with cutoff one. A false predicate has no witnesses, so it meets every small-side bound of Theorem~\ref{thm:all-positive}. If \(u\) predicates hold, the resulting high-Shannon profile has depth \(L-u\). For even \(L\) it accepts odd \(u\), and for odd \(L\) it accepts even \(u\), giving the claimed complement in the latter case.
\end{proof}

For example, first test whether \(F\) is satisfiable, then whether both \(F\) and \(G\) are satisfiable, using separate assignments. Prefix lengths \(0,1,2\) give depths \(3,2,1\). Thus the profile rejects precisely when \(F\) is satisfiable and \(G\) is unsatisfiable. Here we may replace every \(b_j\) by \(a_j+1/2\). The lower endpoints increase, so adjacency survives, and lowering an upper endpoint preserves both promised verdicts.

\paragraph{When the SAT list is supplied.}
Suppose a nested SAT list is part of the input and specifies the sampler and thresholds by Theorem~\ref{thm:all-positive} with \(K_i=1\). In this representation parity is deterministically \(\ThetaP\)-complete. For hardness, the score construction of Theorem~\ref{thm:public-erasure} on \(h\) queries gives \(2h+1\) predicates. Take \(L_0=2h+2\). A true prefix of length \(u\) gives depth \(L_0-u\), of the desired parity. For membership, ask all the supplied queries in parallel and compute the parity of \(L-u\). This algorithm depends on having the list. Recovering it from a circuit alone is a separate problem.

\paragraph{A logarithmic schedule.}
At exactly \(L(n)=\lceil\log_2 n\rceil\) we obtain hardness for deterministic polynomial time with \(O(\log |x|)\) \emph{nonadaptive} NP queries. The issue is the cost of writing the output wires. For \(h=O(\log|x|)\) queries let \(r\) be the common polynomially bounded witness length of the score predicates. Set \(s=\max(4,r)\) and \(L_0=2h+2\). With cutoffs one, we may extend to any even \(L\ge L_0\) by appending false predicates. The seed length in Theorem~\ref{thm:all-positive} is
\[
 (2L-1)4(s+1)+r+2s+8\le12L(s+1),
\]
and the output fits within this length. Choose the smallest even \(L\) at least
\[
  \max\bigl(L_0,16,2\lceil\log_2(24(s+1))\rceil\bigr).
\]
Then \(2^{L/2}\ge L\) and \(2^{L/2}\ge24(s+1)\). Their product leaves room to pad the output to \(n=2^L\ge12L(s+1)\). Since \(L=O(\log|x|)\), the padding is polynomial. For a polynomial number of source queries the same prescription could require exponentially many wires. Full \(\ThetaP\)-hardness at this logarithmic schedule remains open.

\section{The membership-query obstruction at arbitrary depth}\label{sec:all-query}
Suppose the sampler can ask whether a proposed witness is accepted, but cannot inspect the circuit that checks it. Could it realize the parity of an ordinary nested count list, with no extra restriction on small counts? We give a lower bound even when the sampler may choose each question after seeing the earlier answers. The cost is the number of questions needed to generate \emph{one} output. Only the parity of the resulting depth is prescribed.

\pagebreak[4]
\begin{samepage}
\begin{theorem}\label{thm:all-query}
Fix integers \(L\ge3\) and \(h\ge3\), put \(k=2^h\) and a universe of size \(M=k^2\). There are \(L-1\) membership oracles. A query specifies an oracle and an element and returns its membership bit. Each oracle represents an arbitrary set of size \(k\) or \(4k\), with cutoff \(4k\). Promise that the large verdicts form a prefix of length \(u\). The sets themselves need not be nested. Apart from the public parameters, the sampler learns about them only through its queries. Suppose one adaptive classical sampler has a legal high-Shannon \(L\)-order profile on every promised list. Its public threshold pairs are common to all lists with these parameters and their gaps are at least \(g>0\). If the sampler's depth has the parity of \(L-u\), its worst-case number \(q\) of membership queries per sampled output satisfies
\[
 q\ \ge\ 10^{-5} k\,\min\{(1-2^{-g})^2,\ L^{-2}\}.
\]
The constant is independent of \(L\). If \(L\) and \(1/g\) are polynomially bounded in \(h\), the cost is at least \(2^h/\operatorname{poly}(h)\) for elements represented by \(2h\) bits.
\end{theorem}
\end{samepage}
\begin{proof}
Write \(\xi=1-2^{-g}\) and \(T=\max(L,1/\xi)\). Suppose \(q<10^{-5}k/T^2\), so in particular \(q<k/2\). We bound the probability of depth one for independent uniform large sets in two ways.

\emph{Enlarging one set at a time.}
Begin with any all-small list. In order, enlarge each set to a uniformly chosen \(4k\)-element superset, making the choices independently. All intermediate lists satisfy the promise, and the required parity changes at every step. Our first claim is that an increase in depth is unlikely.

Condition on the history before one enlargement. If the old depth is \(d<L\), an increase would move order \(j=d+1\) from low to high. We have \(j\ge2\) by the high-Shannon promise. Since both laws use the same thresholds, their collision probabilities would satisfy
\[
 \frac{M_j(\text{new law})}{M_j(\text{old law})}
 \le 2^{-(j-1)g}=(1-\xi)^{j-1}.
\]
Fix a random tape (all the coins of the old sampler) and record the queries and answers as its transcript. Each old negative answer from the oracle being enlarged changes with probability \(3k/(M-k)\). Until one of these answers changes, the adaptive sampler asks exactly the old questions. Thus the probability that the transcript changes is at most \(\omega=3kq/(M-k)\le4q/k\) by a union bound.

Now fix a \(j\)-tuple of old tapes whose outputs agree. With probability at least \(1-j\omega\) all their transcripts survive the enlargement, so the outputs still agree. For a given enlargement let \(Z\) be the mass of old colliding tuples whose transcripts survive. Then \(Z\le M_j(\text{new law})\), and
\[
 \mathbb E\big[M_j(\text{old law})-Z\big]\le j\omega M_j(\text{old law}).
\]
The old collision probability cancels even if it is tiny. By Markov's inequality the chance of a depth increase is at most
\[
 \frac{j\omega}{1-(1-\xi)^{j-1}}
 \le \omega\left(j+\frac{j}{(j-1)\xi}\right)
 \le \omega(L+2/\xi).
\]
For the first inequality use \((1-\xi)^{j-1}\le1/(1+(j-1)\xi)\), which follows from Bernoulli's inequality. At depth \(L\) an increase is impossible. The probability of any increase over the \(L-1\) steps is therefore at most \(12(q/k)T^2<1/4\).

Without an increase, alternating parity requires \(L-1\) strict decreases in \(\{1,\ldots,L\}\). The only such path is \(L,L-1,\ldots,1\). Every starting list admits this path with positive probability. Since its initial depth is fixed, \emph{every} all-small list has depth \(L\). If we now start with independent uniform small sets, symmetry makes the terminal sets independent uniform large sets. Their depth is one with probability greater than \(3/4\).

\emph{Thinning the terminal sets.}
Fix an all-large list \(\mathcal U\) and let \(Q\) be its output law. Independently replace each set by a uniformly chosen \(k\)-subset of itself. Let \(P\) be the average output law over these choices. Each thinned list has depth \(L\), so orders two and three are high. Convexity gives \(M_2(P)\le2^{-b_2}\) and \(M_3(P)\le2^{-2b_3}\).

Fix a sampler tape on \(\mathcal U\). In this argument \(H_i\) counts the distinct positive queries to set \(i\), and \(H=\sum_i H_i\) counts them over all sets. Write \((a)_b=a(a-1)\cdots(a-b+1)\) with \((a)_0=1\). Thinning keeps every negative answer. The probability \(\lambda\) that it also keeps all the positive answers is
\[
 \lambda=\prod_i\frac{(k)_{H_i}}{(4k)_{H_i}}\ge8^{-H}.
\]
Indeed, each factor for an additional distinct positive answer is at least \(1/8\) because \(q<k/2\). Keeping all these answers preserves the entire transcript, even for an adaptive sampler.

Write \(P_y=P(y)\), \(Q_y=Q(y)\), and condition on the output \(y\) of the sampler before thinning. The unchanged transcripts alone give
\(P_y\ge Q_y\,\mathbb E[\lambda\mid y]>0\) whenever \(Q_y>0\). Thus we may set \(Z_y=Q_y/P_y\) on the support of \(P\). To control this ratio let \(W(\mathcal U)=\mathbb E_{\rm tape}512^H-1\). Jensen's inequality for \(x^{-3}\) gives
\[
 \mathbb E_P Z^4=\sum_{y:Q_y>0}Q_y Z_y^3
 \le\mathbb E_{\rm tape}\lambda^{-3}\le\mathbb E_{\rm tape}512^H
 =1+W(\mathcal U).
\]

\emph{Comparing the endpoint moments.}
At depth one, \(M_2(Q)\ge2^{-a_2}\). The order-two gap gives \(M_2(P)\le(1-\xi)M_2(Q)\), and \(a_2<b_3\) gives \(\sqrt{M_3(P)}<M_2(Q)\).
To use both inequalities, write the difference of second moments as \(\mathbb E_P[P_y(Z_y^2-1)]\), where \(y\) is drawn from \(P\). Since \(\mathbb E_P Z=1\), we have \(\mathbb E_P Z^2\ge1\), whence
\(\mathbb E_P(Z^2-1)^2\le\mathbb E_P Z^4-1\le W(\mathcal U)\).
By Cauchy--Schwarz,
\[
 \big|M_2(Q)-M_2(P)\big|
 \le \sqrt{M_3(P)}\,\sqrt{\mathbb E_P(Z^2-1)^2}
 \le \sqrt{M_3(P)W(\mathcal U)}.
\]
Since the left side is at least \(\xi M_2(Q)\), depth one requires \(W(\mathcal U)\ge\xi^2\).

Finally draw the large sets independently and uniformly. Conditional on the transcript so far, a fresh query in the chosen set has probability at most \(4k/(M-q)\) of a positive answer. A repeated query never increases \(H\). Thus the conditional expected multiplier of \(512^H\) is at most \(1+511\cdot4k/(M-q)\) per query. Iterating over at most \(q\) queries yields
\[
 \mathbb E_{\mathcal U}W(\mathcal U)\le
 (1+511\cdot4k/(M-q))^q-1\le8176q/k .
\]
Here \(4k/(M-q)\le8/k\) and \(e^x-1\le2x\) at \(x=4088q/k<1\). Markov's inequality now bounds the probability of depth one by \(8176q/(k\xi^2)<1/4\), contradicting the earlier lower bound of \(3/4\). Finally \(\xi\ge\min(g,1)/2\), which gives the exponential bound.
\end{proof}

\begin{corollary}\label{cor:oracle-small}
In the model of Theorem~\ref{thm:all-query}, each of the following tasks needs \(\Omega((1-2^{-g})^2 k)\) queries per sampled output.
\begin{enumerate}
\item Given two independently promised sets, produce a legal high-Shannon three-order profile of depth two exactly when the first set is large and the second small.
\item Given three sets whose large verdicts form a prefix, produce a legal high-Shannon four-order profile of odd depth exactly when the prefix has odd length.
\end{enumerate}
\end{corollary}
\begin{proof}
For the first task restrict to nested verdicts. As the prefix grows, the required depth parity is odd, even, odd. Apply Theorem~\ref{thm:all-query} with \(L=3\). The second task uses \(L=4\). In both cases \(\min(\xi^2,L^{-2})\ge\xi^2/L^2\) for \(\xi=1-2^{-g}\).
\end{proof}

For general nested \(\GC\) lists, a construction realizing \emph{exact} depth at four orders would also solve the independent two-count task. Form \((G,U,B)\), where \(G\) is always large and \(U\) is the circuit for the disjunction in Proposition~\ref{prop:pair}. Each membership query to \(U\) costs at most two queries to the original sets. The large prefix has length \(s=1,2\) or \(3\), with \(s=2\) exactly when \(A\) is large and \(B\) is small. Depth \(4-s\) makes the fourth order low in all cases. Dropping it would give the first construction in Corollary~\ref{cor:oracle-small}.

G\"o\"os et al.~\cite[Section 1.3]{goos} obtain an oracle relative to which \(\class{SBP}\) is not closed under intersection. Aaronson et al.~\cite{akkt} prove quantum query lower bounds for estimating set size with quantum witnesses or samples. Here a classical sampler must satisfy several entropy promises at common thresholds. It may adapt or repeat queries and retain witness identities in the output. Explicit circuits would also allow a reduction to inspect gates and choose thresholds accordingly.

\section{Complexity by regime and open comparisons}\label{sec:questions}
Here \(n\) is the output length. We use deterministic polynomial-time many-one reductions unless indicated otherwise.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.33\linewidth}Y@{}}\toprule
Profile & Complexity of deciding odd depth\\ \midrule
One to three orders & \(E_1\) is \(\NISZK\)-complete and \(E_2^+\) is \(\prSBP\)-complete. Both increases \(E_1<_m^P E_2<_m^P E_3\) are strict unless the polynomial hierarchy collapses to level two.\\[3pt]
Fixed \(L\ge3\) & Even \(L\) gives hardness for \(\mathrm{BH}_{L-1}(\mathrm{NP})\), odd \(L\) for its complement. Both bounds hold with high Shannon entropy.\\[3pt]
Exactly \(\lceil\log n\rceil\) orders & Hard for polynomial time with \(O(\log |x|)\) nonadaptive NP queries on source input \(x\).\\[3pt]
Explicit polynomial length, or exactly \(\lfloor\sqrt n\rfloor\) & Deterministically \(\ThetaP\)-hard. Complete for \(\BPTheta\) under bounded-error randomized reductions. Both hold for public-threshold archives.\\[3pt]
Prescribed polynomial-time computable \(L(n)\le n^e\) with capped exponents & For \((j-1)b_j\le c\log_2 n\) at every \(j\ge2\) and fixed \(c>0\), the problem is \(\NISZK\)-complete at gap floor \(n^{-(e+2)}\). With high Shannon entropy, bounded-error sampling suffices.\\
\bottomrule\end{tabularx}
\end{center}

\paragraph{Where is randomness needed?}
At the square-root length, the reduction in Theorem~\ref{thm:public-erasure} is deterministic. The algorithm in Theorem~\ref{thm:random-parallel} uses random challenges to turn each promised test into NP questions. Can one read the depth parity of an arbitrary promised circuit with a single deterministic batch of NP queries? Section~\ref{sec:all-orders} gives such an algorithm when the nested SAT list is supplied. In the other direction, does hardness for all of \(\ThetaP\) persist with exactly \(\lceil\log n\rceil\) orders?

\paragraph{Can a list of ordinary counts be realized?}
For fixed \(L\), the list problem \(\mathcal C_L\) captures procedures that produce \(L-1\) individually promised \(\prSBP\) queries with a prefix of large answers and apply the prescribed parity rule. Indeed, each query reduces to \(\GC\) with its verdict preserved, and a list is itself such a batch. Our Boolean hierarchy bounds concern total NP languages. A difference hierarchy for promise problems would require a common promise convention and a way to make independent predicates nested.

Theorem~\ref{thm:nested} gives \(E_L^+\le_m^P\mathcal C_L\). Does the converse hold for explicitly given circuits? At \(L=2\) a single active count suffices. At \(L=3\), Proposition~\ref{prop:pair} reduces the question to realizing even depth exactly when the first of two independent counts is large and the second small. Appendix~\ref{sec:two-counts} does this with an extra bound on the second small count. Appendix~\ref{sec:four} gives a four-order construction in which both later small counts may be positive. Theorem~\ref{thm:all-query} rules out a general polynomial-query construction with common thresholds and membership access alone. The case of explicit circuit descriptions remains open.

A converse for \(E_L^+\) would still leave the Shannon test in \(E_L\). The first open comparison in the full sequence is whether \(E_4\le_m^P E_3\).

\appendix
\section{Two counts in one sampler}\label{sec:two-counts}
At three orders the only even depth with high Shannon entropy is two. To realize the difference in Proposition~\ref{prop:pair}, we want order two to be high when \(B\) is small. In that case order three should be low precisely when \(A\) is large. We give \(A\) and \(B\) separate output words, keeping the ordinary factor-two promise on \(A\) and imposing a stronger bound when \(B\) is small. In particular, \(B\) may be an independent satisfiability test.

\begin{theorem}\label{thm:mixed-pair}
Let \(A,B\) be Boolean circuits with \(r_A,r_B\) input bits. Put \(p_A=\#A/2^{r_A}\), \(p_B=\#B/2^{r_B}\), \(\pi_i=K_i/2^{r_i}\), and assume \(1\le K_i\le2^{r_i}\). Define
\[
 h=2+r_B-\lfloor\log_2 K_B\rfloor,\qquad x=2h+4,\qquad
 s=2^{-x}\pi_A .
\]
Promise that \(p_A\ge\pi_A\) or \(p_A<\pi_A/2\), and that \(p_B\ge\pi_B\) or \(p_B\le s\). A deterministic polynomial-time construction produces a high-Shannon three-order sampler with threshold widths at least half a bit. Its depth is 2 exactly when \(A\) is large and \(B\) is small. It has depth 3 when both are small, and depth 1 whenever \(B\) is large.
\end{theorem}
\begin{proof}
\emph{Assigning the two words.}
Put \(v=2(x+r_A)+4\). On \(x\) random selector bits, use the prefix \(00\) to select \(B\) and the all-ones string to select \(A\). These events are disjoint, with probabilities \(1/4\) and \(2^{-x}\), respectively. Run the selected circuit on fresh uniform bits. If it accepts, output the word assigned to that circuit. If no circuit is selected or the selected circuit rejects, output an independent uniform \(v\)-bit string with a third tag.

Use two leading bits for the three tags and a zero suffix for each fixed word. This gives \(n=v+2\) before padding. The number \(r_B\) may be much larger than \(v\), so append fixed zeros if necessary to make the output at least as long as the seed. All wire counts are polynomial in the input size and the padding preserves every entropy.

The fixed words have masses \(u=2^{-x}p_A\) and \(w=p_B/4\). Their tags separate their contributions, giving
\[
 M_j=u^j+w^j+(1-u-w)^j 2^{-(j-1)v}\qquad (j=2,3).
\]
Since \(h\ge2\), every output has probability at most \(1/4\). Thus \(H_1\ge2\) and we may take \((a_1,b_1)=(0,1)\).

\emph{Choosing the cutoffs.}
For order two use the mass guaranteed by a large \(B\). For order three use the mass \(s\) supplied by \(A\) at its cutoff. Set
\[
 (a_2,b_2)=(2h,2h+1),\qquad
 a_3=\tfrac32(x+r_A-\lambda),\quad b_3=a_3+\tfrac12,\quad
 \lambda=\lfloor\log_2 K_A^8\rfloor/8 .
\]
The bit length of \(K_A^8\) gives \(\lambda\). Writing \(c=\frac32\log_2(1/s)\), we have \(c\le a_3<c+3/16\). The first adjacency is immediate, and \(b_3\ge3x/2+1/2>2h=a_2\) gives the second. All endpoints lie in \([0,n]\) and can be chosen without knowing the counts.

\emph{Reading the orders.}
If \(B\) is large, \(w\ge\pi_B/4\ge2^{-h}\). This word alone gives \(H_2\le2h\) and \(H_3\le3h/2\le a_3\), regardless of \(A\). If \(B\) is small, \(w\le s/4\le2^{-x}/4\). Even with \(p_A=1\) the second moment satisfies \(M_2\le3\cdot2^{-2x}\le2^{-b_2}\). Thus order two is high exactly when \(B\) is small.

Keep \(B\) small. If \(A\) is large then \(u\ge s\), giving \(H_3\le c\le a_3\). Otherwise \(u<s/2\), and \(s\ge2^{-(x+r_A)}\) gives \(2^{-2v}\le s^3/64\). Hence
\[
 M_3<(s/2)^3+(s/4)^3+s^3/64=10s^3/64<s^3/4.
\]
It follows that \(H_3>c+1>b_3\), as required.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
\(A\)&\(B\)&\(H_1,H_2,H_3\)&Depth\\ \midrule
small & small & high, high, high & 3\\
large & small & high, high, low & 2\\
small & large & high, low, low & 1\\
large & large & high, low, low & 1\\
\bottomrule\end{tabular}
\end{center}

How much room does the extra bound leave? For \(r_A=1,K_A=1,r_B=4k,K_B=2^{3k}\) we have \(h=k+2\) and \(s=2^{-2k-9}\). Thus \(B\) may have up to \(2^{2k-9}\) accepting strings on the small side when \(k\ge5\). Its large side starts at \(2^{3k}\). The ordinary promise would allow every count strictly below \(2^{3k-1}\) on the small side.

Write \(\mathrm{DP}\) for the class of differences of two NP languages and \(\mathrm{coDP}\) for their complements.
\begin{corollary}\label{cor:dp}
For an unrestricted first GapCount input and a second satisfiability circuit, the event that the first count is large and the second circuit is unsatisfiable reduces to \(\overline{E_3^+}\). In particular \(\overline{E_3^+}\) is \(\mathrm{DP}\)-hard, and \(E_3^+\) and \(E_3\) are \(\mathrm{coDP}\)-hard.
\end{corollary}
\begin{proof}
Take \(K_B=1\). An unsatisfiable circuit has zero accepting mass, and any satisfying assignment meets the large cutoff. If \(K_A>2^{r_A}\), replace the necessarily small first instance by a fixed small one. Theorem~\ref{thm:mixed-pair} now gives the first reduction.

With \(K_A=1\) as well, even depth recognizes SAT--UNSAT, the problem of deciding whether the first circuit is satisfiable and the second unsatisfiable. This is the circuit form of the \(\mathrm{DP}\)-complete problem of Papadimitriou and Yannakakis~\cite[Lemma 1, journal version]{facets}. Indeed, for a difference of two NP languages, reduce their two membership tests separately to satisfiability. Complementing the result and including the high-Shannon restriction in \(E_3\) give the other claims.
\end{proof}

Proposition~\ref{prop:pair} goes in the opposite direction with two ordinary \(\GC\) tests. To match that comparison here we would need to allow the full range of small counts for \(B\).

\section{Three nested counts in four orders}\label{sec:four}
With three nested counts, one distinguished output suffices. We add the contributions of all three circuits to its mass. We want order two to detect a large third count, order three to detect a large count in either of the last two positions, and order four to detect any large count. The following choice of weights allows each of the last two positions to contribute as much as \(z/16\) on its small side, where \(z\) is the mass contributed by the first count at its cutoff.

\begin{theorem}\label{thm:four-positive}
For three Boolean circuits let \(r_i\) be their witness lengths, \(1\le K_i\le 2^{r_i}\) their cutoffs,
\(p_i=\# A_i/2^{r_i}\), and \(\pi_i=K_i/2^{r_i}\). Define
\[
 s=\max\bigl(4,\ \max_{1\le i\le3}(r_i-\lfloor\log_2 K_i\rfloor)\bigr),
 \quad (e_1,e_2,e_3)=(16s,4s,s),\quad z=2^{-e_1}\pi_1 .
\]
Large means \(p_i\ge\pi_i\) in every position. Small means \(p_1<\pi_1/2\) at the first position, and \(2^{-e_i}p_i\le z/16\) at positions \(i=2,3\). On the nested words \(SSS,GSS,GGS,GGG\), one deterministic polynomial-time construction gives high-Shannon four-order samplers of depths \(4,3,2,1\), respectively. All thresholds are rational and all bands are at least half a bit wide.
\end{theorem}
\begin{proof}
Since each \(\pi_i\ge2^{-s}\), we have \(2^{-17s}\le z\le2^{-16s}\). For \(i=2,3\), the bound \(2^{-e_i}p_i\le z/16\) therefore implies \(p_i<\pi_i/2\).

Take \(v=32s\). On \(e_1\) random bits select circuit \(i\) if the first one occurs at position \(e_i\). The three disjoint events have probabilities \(2^{-e_i}\). Run the selected circuit on a fresh uniform witness. On acceptance output the distinguished word. In all other cases output an independent uniform \(v\)-bit string with a different leading tag. The selector and output lengths are polynomial. Append fixed zeros if needed to meet the seed-length convention. The mass \(w\) of the distinguished word and the higher moments satisfy
\begin{equation}
 w=\sum_{i=1}^3 2^{-e_i}p_i,\qquad
 M_j=w^j+(1-w)^j\,2^{-(j-1)v}\quad (j=2,3,4).
 \label{eq:four-moments}
\end{equation}
As \(s\ge4\), the sum of the selector probabilities is below \(1/2\), and each other word has mass at most \(2^{-v}\). Hence \(H_1\ge1\). Take \((a_1,b_1)=(0,1)\) and
\[
 \begin{aligned}
 a_2&=4s, & b_2&=a_2+1,\\
 a_3&=15s/2, & b_3&=a_3+1,\\
 a_4&=\tfrac43(16s+r_1-\lambda), & b_4&=a_4+\tfrac12,
 & \lambda&=\lfloor\log_2(K_1^8)\rfloor/8 .
 \end{aligned}
\]
Compute \(\lambda\) from the bit length of \(K_1^8\). For \(c=\frac43\log_2(1/z)\) the rounding gives \(c\le a_4<c+1/6\). In particular \(a_2<a_3<a_4\) and \(b_4<68s/3+2/3<v\), which verifies adjacency and the output range.

\emph{Order two.}
A large third count gives \(w\ge2^{-2s}\), hence \(H_2\le a_2\). If it is small, even the full selector weights at the two preceding positions give only
\(w\le2^{-4s}+2^{-16s}+z/16\le2^{1-4s}\).
By~\eqref{eq:four-moments}, \(M_2\le2^{2-8s}+2^{-32s}\le2^{-b_2}\).

\emph{Order three.}
A large count at either later position gives \(w\ge2^{-5s}\), so \(H_3\le15s/2=a_3\). If both are small they contribute at most \(z/8\) together, whence \(w\le2^{-16s}+z/8\le2^{1-16s}\). It follows that \(M_3\le2^{3-48s}+2^{-64s}\le2^{-2b_3}\).

\emph{Order four.}
Any large count gives \(w\ge z\) and \(H_4\le c\le a_4\). If all are small, \(w<z/2+z/8=5z/8\). The uniform term is at most \(2^{-3v}\le z^4/16\), so
\[
 M_4<\bigl((5/8)^4+1/16\bigr)z^4< z^4/4.
\]
Thus \(H_4>c+2/3>b_4\). Together the three tests make exactly the last \(j\) orders low on a prefix of \(j\) large counts.
\end{proof}

For an example with two positive small counts, set \(r_1=K_1=1\), \(r_2=r_3=R\ge65\) and \(K_2=K_3=2^{R-4}\). Then \(s=4\) and \(z=2^{-65}\). At positions two and three the bounds on the weighted contributions permit counts as large as \(2^{R-53}\) and \(2^{R-65}\), respectively. Taking all \(K_i=1\) instead gives the following application to arbitrary satisfiability tests with nested answers.

\begin{corollary}\label{cor:bh-three}
The four-order problem \(E_4\) and its high-Shannon restriction \(E_4^+\) are hard for the third level \(\mathrm{BH}_3(\mathrm{NP})\) of the Boolean hierarchy under deterministic polynomial-time many-one reductions.
\end{corollary}
\begin{proof}
By the level convention of Section~\ref{sec:all-orders} for the Boolean hierarchy~\cite{caibh}, a language at level three has the form \((A\setminus B)\cup C\), with \(A,B,C\in\mathrm{NP}\). Use the nested NP languages
\[
 A\cup C,\qquad (A\cap B)\cup C,\qquad C.
\]
On \(C\) all three tests hold. Outside \(C\) an odd number hold exactly on \(A\setminus B\). Form the three satisfiability circuits and take \(K_i=1\) in Theorem~\ref{thm:four-positive}. A false predicate contributes zero and a true one meets its cutoff. A prefix of length \(j\) gives depth \(4-j\), of the same parity as \(j\), with high Shannon entropy throughout.
\end{proof}

This gives a direct realization of the third level and allows positive small counts in the more general construction. It leaves open whether the full problems \(E_3\) and \(E_4\) have distinct degrees under deterministic many-one reductions.

\clearpage

\bibliographystyle{plain}
{\small\bibliography{references}}
\end{document}